\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=1.11in,top=1in,bottom=1.04in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{005B68}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink,
 pdftitle={How often can an entropy inequality fail on one observation?},
 pdfauthor={Joshua Nunley},pdfkeywords={information inequalities, surprisal, rare events, functional dependencies, degree counts}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\K}{\mathcal K}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}

\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title{\vspace{-3em}\LARGE\bfseries How often can an entropy inequality fail on one observation?}
\author{Joshua Nunley}
\date{\small 23 December 2026 (version 2)\vspace{-1em}}
\begin{document}
\maketitle
\begin{abstract}
Replace each entropy in a valid homogeneous linear information inequality by the negative log probability observed in that projection. What is the chance that the resulting inequality fails by at least $t$? We determine the sharp exponential moment and lower tail rate for arbitrary finite laws subject to functional dependencies. Given validity, one minimum cut on the listed terms computes the rate. Uniform sampling from tables of distinct rows already gives sharpness. More generally, the simultaneous normalized log losses on an event of probability $\exp(-nr+o(n))$ are exactly the sum of an almost-entropic profile obeying the dependencies and an increasing profile with top entry $r$ and bottom entry zero. We use this description to price simultaneous violations and determine the optimal power of table size bounding sums of signed products of fiber sizes. For projected completions we characterize the joint exponents of local counts and global degree statistics by a single entropy profile of coupled rows.
\end{abstract}
\noindent{\small OpenAI Codex developed arguments and prepared this paper under the author's direction. Section~\ref{sec:scope} describes contributions and verification limits.}

\section{One observation}

For a pair $(X,Y)$ with law $P$, the logarithm
\[
                   \log\frac{P(X,Y)}{P_X(X)P_Y(Y)}
\]
has nonnegative mean. It can be negative at a particular observation. Its chance of being at most $-t$ is at most $e^{-t}$, since the mean of the reciprocal likelihood ratio is at most one. This simple argument depends on a special feature of mutual information. The denominator is itself a probability law. A more complicated entropy inequality can have many overlapping terms, with no such visible normalization.

\begin{table}[ht]
\centering
\caption{Largest violation probability at exponential scale for finite laws with unrestricted alphabets and no dependencies. Each test must fail by at least $t$ nats. The Zhang--Yeung normalization is in \eqref{eq:zy}.}\label{tab:cost}
\begin{tabular}{@{}ll@{}}
\toprule
Entropy test & Supremum as $t\to\infty$\\
\midrule
$H(X\mid Y)\ge0$ & zero\\
$I(X;Y\mid Z)\ge0$ & $e^{-t}$\\
$I(X;Y)\ge0$ and $I(XY;Z)\ge0$ together & $e^{-2t}$\\
Zhang--Yeung & $\exp(-t/6+O(1))$\\
\bottomrule
\end{tabular}
\end{table}

We show that every valid homogeneous linear entropy inequality has a sharp rate determined by which terms contain which others. For example, adding the absolute negative coefficients in the Zhang--Yeung test would give eleven in the denominator in Table~\ref{tab:cost}. The right number is six. For simultaneous failures the overlap can matter even when every individual test has rate one.

\clearpage
\lead{From probabilities to tables.}
If a row is sampled uniformly from a table of $m$ distinct rows, then the negative log probability of its projection to columns $A$ equals $\log m$ minus the log of its fiber size. A very large product of fiber sizes might be attained on a large regular part of the table, or the contribution of a single exceptional row might dominate the whole sum. Both effects will enter an exact formula. When only \emph{distinct projected} completions count, the other rows that supply these completions must also be represented. This leads to a joint entropy test for local counts and global degree statistics on one table.

\lead{Conventions.}
All logarithms are natural. Fix a nonempty finite set $V$ of coordinates. Alphabets are finite and can vary. A fixed list of functional dependencies $A\to B$ means that any two support rows agreeing on $A$ agree on $B$. A set of columns is closed if it contains the right side of every dependency whose left side it contains. Write $\cl A$ for the least closed superset of $A$, $O=\cl\varnothing$, and $L$ for the finite poset of closed sets ordered by inclusion, with top $V$. With no dependencies, $L$ is the Boolean lattice. A table obeys the dependencies exactly when the agreement set of every pair of rows is closed.

At any support point $x$ define the surprisal and entropy profiles
\[
                 s_A^P(x)=-\log P_A(x_A),\qquad H_P(A)=\E_P s_A^P .
\]
Projection onto $A$ gives the same partition of the support as projection onto $\cl A$. We freely identify a profile on $L$ with its extension by closure. Its coordinate at $O$ is zero. For a form $F(v)=\sum_A a_A v_A$, combine coefficients with the same closure. We state explicitly when the original sum of coefficients is needed.

\section{The sharp exponential moment}\label{sec:moment}

Call $F$ valid if $F(H_P)\ge0$ for every finite law obeying the dependencies. Write $Y=F(s^P)$. A family $U\subseteq L$ is upward closed if $C\in U$ and $C\subseteq C'\in L$ imply $C'\in U$. Define its contribution to the cost by summing the \emph{negated} coefficients on it, and put
\begin{equation}\label{eq:cost}
             c(F)=\max_{\substack{U\text{ upward closed}\\O\notin U}}
                           -\sum_{A:\,\cl A\in U} a_A .
\end{equation}
The empty choice is allowed, so $c(F)\ge0$.

\begin{theorem}[One observation]\label{th:moment}
Fix $\lambda>0$. The following statements are equivalent.
\begin{enumerate}
\item $F$ is valid and $\lambda c(F)\le1$.
\item $\E_P e^{-\lambda Y}\le1$ for every permitted law.
\item The same bound holds for the uniform law on every nonempty table of distinct rows obeying the dependencies.
\end{enumerate}
If these conditions fail, the supremum of the moments over such tables is infinite. For valid $F$ of cost zero, $Y\ge0$ at every support point. For valid $F$ of cost $c>0$ there is a constant $C>0$ such that, for every $t>0$,
\begin{equation}\label{eq:tail}
  C e^{-t/c}\le
    \sup_{\text{uniform tables}} P\{Y\le-t\}
     \le \sup_P P\{Y\le-t\}\le e^{-t/c}.
\end{equation}
\end{theorem}

The constant $C$ can depend on the form and schema. The exponent concerns a supremum over laws. A fixed finite law has a bounded loss on its support.

\subsection{What a change of law costs}\label{sec:transfer}

Let $Q$ be any law supported on the support of $P$. Write
\[
              d_A=D(Q_A\Vert P_A)
                  =\sum_{u:\,Q_A(u)>0}Q_A(u)\log\frac{Q_A(u)}{P_A(u)} .
\]
Then
\begin{equation}\label{eq:cross}
              \E_Q s^P=H_Q+d,\qquad
              d_O=0,\qquad d_A\le d_B\quad(A\subseteq B).
\end{equation}
The identity follows by adding and subtracting the log probabilities under $Q$. The inequalities follow by the log-sum inequality on each fiber. Both profiles respect closure since the partitions coincide. In particular $d$ belongs to the cone $\M$ of increasing profiles on $L$ vanishing at $O$.

The positive level sets of $d$ are upward closed and omit $O$. Integrating their indicators from zero to $d_V$ gives
\begin{equation}\label{eq:layers}
                   -F(d)\le c(F)d_V .
\end{equation}
Equivalently, with $\D=\{d\in\M:d_V\le1\}$, we have $c(F)=\max_{d\in\D}-F(d)$. Indeed the indicators themselves belong to $\D$. This is the order geometry of marginal relative entropy \citep[Prop.~2]{ibinson}.

The dependencies survive reweighting, so for valid $F$,
\begin{equation}\label{eq:change}
              -\E_Q Y\le c(F)D(Q\Vert P).
\end{equation}
For $Z=\E_P e^{-\lambda Y}$ take $Q(x)=P(x)e^{-\lambda Y(x)}/Z$. The elementary Gibbs identity gives
\[
        \log Z=-\lambda\E_QY-D(Q\Vert P)
                \le (\lambda c(F)-1)D(Q\Vert P).
\]
This proves the moment bound including its endpoint. Apply Markov's inequality at $\lambda=1/c$ for the upper bound in \eqref{eq:tail}. At $c=0$ take $Q$ concentrated on one observation in \eqref{eq:change}.

More locally, if $b+F(H_Q)\ge0$ for \emph{every} reweighting of one fixed support, the same upper proof works there with $b+Y$. Alphabet and projected support bounds are allowed. Independence or a prescribed input distribution can fail under reweighting. For example, fixing the entropy of a biased binary variable makes its difference from the prescribed entropy zero on average but the two corresponding observed differences have opposite signs.

\subsection{One row certifies sharpness}\label{sec:rare}

Suppose $c=c(F)>0$ and choose a maximizing $U$ in \eqref{eq:cost}. The maximal closed sets $C_1,\ldots,C_k$ outside $U$ are proper since $V\in U$. There is at least one since $O\notin U$. Start with the all-zero row. For each $C_j$ add $M$ rows that vanish exactly on $C_j$, using a private fresh label in every remaining coordinate of each added row. Two distinct rows agree on a $C_j$ or an intersection of two such sets. This verifies every dependency, including ones with empty left side.

There are $m=1+kM$ rows. At the distinguished row, the loss on $A$ is exactly $\log m$ if $\cl A\in U$. Otherwise its fiber contains at least $M+1$ rows, so its loss lies in $[0,\log k]$. With $B=\sum_A|a_A|\log k$ we get
\[
                     Y(0)\le -c\log m+B .
\]
The contribution of the row to the moment is at least $e^{-\lambda B}m^{\lambda c-1}$, which is unbounded when $\lambda c>1$. For the lower tail take $M=\lceil e^{(t+B)/c}\rceil$. Then $Y(0)\le-t$ and $1/m\ge (1+2k)^{-1}e^{-(t+B)/c}$. This proves the asserted constant-factor lower estimate. Without dependencies one may also use arbitrary probabilities on binary coordinates. Give the origin probability $\eps$ and distribute $1-\eps$ equally over the indicators of the complements of the $C_j$. The selected losses are $\log(1/\eps)$ and the others are bounded as $\eps\downarrow0$.

\subsection{Why uniform tables suffice for validity}\label{sec:types}

A table is quasi-uniform if the uniform law on its rows induces the uniform law on each projected support. We record the type construction used several times below \citep[Thm.~4.1]{chan}.

\begin{lemma}[One joint type]\label{lem:types}
Let $\K$ be the closure of the positive multiples of entropy profiles of permitted finite laws. For every $h\in\K$ there are quasi-uniform tables $R_n$ obeying the dependencies with
\[
              n^{-1}\log|\pi_A R_n|\longrightarrow h_A
\]
simultaneously for all $A$. The same construction preserves any specified identifications of coordinates across several random rows when the joint law is used.
\end{lemma}
\begin{proof}
For a finite law approximate the positive probabilities on its support by rationals summing to one. With rational law $Q$ and a multiple $l$ of the common denominator, use all sequences of support rows with counts $lQ(x)$. Group each column into one word. The projected table is the full type class with counts $lQ_A$, by transitivity of position permutations and equivariance of projection. All fibers of a projection have equal size. Log projection sizes are $lH_Q(A)+O_Q(\log(l+1))$ by the multinomial formula. Dependencies and shared variables hold coordinatewise.

For a fixed positive multiple $\alpha$ choose $l$ within a bounded distance of $\alpha n$. For a limit of such profiles first approximate each to within $1/j$ using rational laws by continuity. Choose successive cutoffs so the corresponding construction is within another $1/j$ for every $n$ beyond the $j$th cutoff. Use that construction until the next cutoff. A singleton suffices for the zero profile.
\end{proof}

In particular $\K$ is a convex cone. Products of the tables in Lemma~\ref{lem:types}, with paired symbols in each column, add their limiting profiles and preserve the dependencies. If $F$ fails on a law then $F(H_P)<0$ also on some quasi-uniform table by the lemma. Jensen gives a moment greater than one at every positive exponent there. Independent powers of this table multiply the moment, proving unboundedness and completing Theorem~\ref{th:moment}. \hfill$\square$

\section{Computing the cost}\label{sec:cut}

\lead{One sparse cut.}
For each distinct closure of a listed term, other than $O$, assign weight $w_C=-\sum_{\cl A=C}a_A$. Use these closed sets as vertices. Add a source and sink. A positive weight gives an arc from the source of that capacity, and a negative weight gives an arc to the sink of its absolute value. Write $W=\sum_C (w_C)_+$. Add an arc of capacity $W+1$ from each listed proper subset to each listed superset. This is the maximum closure reduction \citep{picard}. Only the listed sets are needed.

The cut leaving the source alone costs $W$. Thus no minimum cut crosses an inclusion arc. Its source side selects an upward family among the listed sets, and its capacity is $W$ minus their total weight. Conversely each such choice extends to $L$ by upward closure, without adding any omitted listed set. The cost in \eqref{eq:cost} is $W$ minus the minimum cut. For rational inputs, repeated dependency closure and ordinary rational maximum flow compute it in polynomial time in the explicit input size. The calculation assumes a separate proof of entropy validity.

The source side also produces a small table description for Section~\ref{sec:rare}. Take the maximal members among the omitted listed sets and $O$. They are proper for a nonempty selection, and their downward closure covers exactly the omitted listed sets among the terms. This suffices for all nonzero coefficients.

A certificate of optimality can consist of this selection and nonnegative transfers $f_{CD}$ on strict inclusions. Indeed
\[
            \sum_{C\in U}w_C\le\sum_C
              \left(w_C-\sum_D f_{CD}+\sum_D f_{DC}\right)_+ .
\]
A transfer can only increase the weight of an upward family. Equality is certified by transfers from a maximum flow. After subtracting the net outgoing transfer, positive vertices have their unused source capacity and negative vertices have minus their unused sink capacity.

\lead{Examples.}
With no dependencies the cost of $I(X;Y\mid Z)$ is one. Selecting just the full set attains it. Selecting $Z$ forces both positive terms as well. If $X\to Y$ is imposed, ordinary $I(X;Y)$ has cost zero since its observed value is the loss on $Y$.

For a less immediate example take the Zhang--Yeung inequality \citep{zy,dfz} in the normalization of \citet[Thm.~1]{dfz},
\begin{equation}\label{eq:zy}
 F= I(A;B)+I(A;CD)+3I(C;D\mid A)+I(C;D\mid B)-2I(C;D).
\end{equation}
Concatenation denotes union. Its coefficients are
\[
\begin{array}{c|rrrrrr}
 \text{sets} & CD,AC,AD & BC,BD & A,AB,BCD & C,D & ACD\\
 \hline
 \text{coefficient per set} & 3 & 1 & -1 & -2 & -4 .
\end{array}
\]
The upward closure of $AB,ACD,BCD$ has weight six. For the matching upper bound transfer one unit from $A$ to $AC$, two from $C$ to $CD$ and two from $D$ to $AD$. Only $AB,ACD,BCD$ retain positive weight. The maximal omitted sets are $AC,BC,AD,BD,CD$. These five sets give the rare row construction. The negative coefficients have total magnitude eleven.

There is also a small finite check on the scale of the answer. Assign weight one to the origin and $10^{12}$ to each binary row vanishing exactly on one of these five sets, then normalize. In this example the moment lies in $[0.8913,0.8914]$ at $\lambda=1/6$ and in $[18.9339,18.9340]$ at $\lambda=1/5$. To verify the intervals, for each row take the $k$th root of $\prod_A P_A(x_A)^{a_A}$ with $k=6,5$. Enclose each root between consecutive multiples of $2^{-60}$ by comparing integer powers and average the endpoints with the original weights.

\section{Which losses can occur together?}\label{sec:joint}

Let $P_n$ vary with the integer scale $n$. An event $E_n$ is a nonempty subset of the support. We say $(v,r)$ occurs if
\begin{equation}\label{eq:event}
 \frac{-\log P_n(E_n)}{n}\to r,\qquad
 \max_{x\in E_n}\norm{n^{-1}s^{P_n}(x)-v}_\infty\to0 .
\end{equation}
The coordinates of $v$ and $r$ are finite. No time structure or independence is required.

\begin{theorem}[Joint losses]\label{th:joint}
The pairs that occur are exactly
\begin{equation}\label{eq:joint}
             v=h+d,\qquad h\in\K,\quad d\in\M,\quad d_V=r .
\end{equation}
Every decomposition can be realized by uniform tables with $\exp(nv_V+o(n))$ rows, of which $\exp(nh_V+o(n))$ form the event.
\end{theorem}
\begin{proof}
Use $Q_n=P_n(\cdot\mid E_n)$ in \eqref{eq:cross}. The full divergence is $-\log P_n(E_n)$. The scaled average loss tends to $v$ and is the sum of two nonnegative profiles. Both are bounded after scaling. Pass to a common convergent subsequence to get \eqref{eq:joint}.

For the converse, realize $h$ by Lemma~\ref{lem:types}. Independently start a second table with the zero row. For each proper closed set $C$ add
\[
                        \lfloor e^{n(r-d_C)}\rfloor
\]
rows with zeros exactly on $C$ and private labels elsewhere, as in Section~\ref{sec:rare}. The fiber at zero on $A$ has size
\begin{equation}\label{eq:levels}
                 1+\sum_{C\in L:\,\cl A\subseteq C\subsetneq V}
                               \lfloor e^{n(r-d_C)}\rfloor .
\end{equation}
Its logarithm is $n(r-d_A)+O_L(1)$. When $\cl A$ is proper it contributes a largest summand, and when it is $V$ the initial one suffices. At $A=\varnothing$ we get log size $nr+O_L(1)$ even if $O=V$, in which case $r=0$. In the product of the two tables take all rows with second component zero. Losses add, and the first table has constant loss on each projection. This gives both limits and counts.
\end{proof}

\subsection{The least cost and its dual}

Define $r_*(v)$ to be the least $r$ in \eqref{eq:joint}, or $+\infty$ when none exists. For $v\in\M$ we have
\begin{equation}\label{eq:min}
             r_*(v)=v_V-\max\{h_V:h\in\K,\ v-h\in\M\}.
\end{equation}
Here $h=0$ is feasible and all feasible $h$ lie in the compact box $[0,v]$. Outside $\M$ no decomposition is possible. For all $v$ on $L$,
\begin{equation}\label{eq:dual}
     r_*(v)=\sup\{-F(v): F\ \text{valid},\ c(F)\le1\}.
\end{equation}
Indeed, $r_*(v)\le t$ for $t\ge0$ exactly when $v\in\K+t\D$. This convex set is closed by compactness of $\D$. A linear form separating $v$ strictly below the set must be nonnegative on $\K$, and its infimum on the set is $-tc(F)$. Divide by the cost if positive, and scale arbitrarily if zero. This proves the lower bound in \eqref{eq:dual}. The upper bound follows from \eqref{eq:layers}. The zero form covers $r_*=0$.

The same rate gives a finite probability bound for any convex set $T$ of profiles,
\begin{equation}\label{eq:finite}
                   P\{s^P\in T\}\le \exp(-\inf_{v\in T}r_*(v)).
\end{equation}
When the probability is positive, the conditional mean belongs to $T$, since it is a finite convex combination. Equation~\eqref{eq:cross} gives a feasible decomposition of that mean with cost equal to the negative log probability.

For example, with two columns and no dependencies let $v_X=v_Y=1/5$ and $v_{XY}=1$. Mutual information gives $r_*\ge3/5$. Take independent columns of entropy $1/5$ each and put the entire displacement $3/5$ on $XY$. The event can have $\exp(2n/5+o(n))$ rows. A single row in a uniform table at this scale would cost one.

\lead{Why the full entropy cone matters.}
On four columns with no dependencies, set $v_\varnothing=0$, all singleton values to two, $v_{AB}=4$, all other pair values to three, and all larger values to four. This vector is increasing and submodular. The increment of a new column starts at two, is one or two after one column, zero or one after two columns, and zero after three. Yet \eqref{eq:zy} takes the value $-1$ on $v$, so \eqref{eq:dual} gives $r_*(v)\ge1/6$. The profile occurs by taking $h=0$ and $d=v$. Replacing $\K$ by the Shannon outer bound in \eqref{eq:min} would return zero cost.

\subsection{Bounds on alphabets}

For arbitrary laws, bounds $\limsup_n n^{-1}\log|\operatorname{supp}(P_n)_i|\le b_i$ add exactly $h_i\le b_i$ to \eqref{eq:joint}. Conditioning proves necessity. For sufficiency keep the first table and replace the second by one row per proper closed $C$, with weight $e^{-nd_C}$, and the origin with weight $e^{-nr}$. Normalize by their sum, between one and $|L|$. The largest weight in a fiber at zero is $e^{-nd_A}$ and only bounded extra alphabets are needed. For uniform tables the same restrictions are insufficient. With one column, $v_V=r=1$ allows $h_V=0$, but distinct rows require $\exp(n+o(n))$ symbols. Section~\ref{sec:degrees} will give a test for uniform tables.

\section{Simultaneous violations}\label{sec:multi}

Take $q\ge1$ linear forms and put $Y=\max_{1\le j\le q}F_j(s^P)$. We ask for the probability that \emph{all} forms fall below the same threshold. Unequal positive thresholds can be absorbed into the forms. Assume only
\[
                       \max_j F_j(h)\ge0\qquad(h\in\K).
\]
By homogeneity and continuity it suffices to check finite laws. The existence of a valid convex combination in a max-information inequality is known \citep[Thm.~16]{decision}. We need the least possible cost of such a combination.

\begin{theorem}[Simultaneous price]\label{th:multi}
For $F_\pi=\sum_j\pi_j F_j$ with $\pi$ a probability vector, put
\begin{equation}\label{eq:multi}
 c_*=\min_{\pi:\,F_\pi\ \mathrm{valid}}c(F_\pi)
    =\sup_{h\in\K,\,d\in\D}\min_j\big(-F_j(h+d)\big).
\end{equation}
The minimum exists and the equality holds. For $\lambda>0$ the bound $\E_P e^{-\lambda Y}\le1$ is universal exactly when $\lambda c_*\le1$. For $c_*=0$ we have $Y\ge0$ pointwise. For $c_*>0$,
\[
         P\{Y\le-t\}\le e^{-t/c_*},\qquad
         \lim_{t\to\infty}\frac1t\log\sup_P P\{Y\le-t\}=-\frac1{c_*}.
\]
All necessity and rate conclusions hold already for uniform tables. If every $F_j$ is valid the right side of \eqref{eq:multi} reduces to a finite linear program, and the lower tail estimate has a constant prefactor as in \eqref{eq:tail}.
\end{theorem}
\begin{proof}
Write $a$ for the right side of \eqref{eq:multi}. It is nonnegative by the zero choice and finite since, for each $h$, at least one index has $F_j(h)\ge0$ and $\D$ is compact. The convex set of vectors $(-F_j(h+d))_j$ is disjoint from the open orthant $(a,\infty)^q$. Separate the two sets weakly, bounding the first from above. The separating functional has nonnegative coefficients because the orthant is unbounded in every positive direction. Normalize their sum to one. The resulting $\pi$ satisfies $-F_\pi(h+d)\le a$ everywhere. Scaling $h$ forces validity of $F_\pi$, and taking $h=0$ gives $c(F_\pi)\le a$. Conversely any valid combination majorizes the minimum in \eqref{eq:multi} after negating the forms, and $-F_\pi(h+d)\le c(F_\pi)$.

Apply Theorem~\ref{th:moment} to the minimizing combination, using $Y\ge F_\pi(s^P)$. For sharpness choose $0<b<c_*$ and a pair in \eqref{eq:multi} giving a minimum greater than $b$. By Theorem~\ref{th:joint} there are uniform tables with $Y\le-nb$ on events of probability $\exp(-nd_V+o(n))$ for all sufficiently large $n$. Take $n=\lceil t/b\rceil$, use $d_V\le1$, then let $b$ increase to $c_*$. When $\lambda c_*>1$, choosing $\lambda b>1$ yields unbounded moments directly.

For individually valid forms take $h=0$ without decreasing the minimum. Maximize $b$ subject to $b\le -F_j(d)$ for all $j$, $0\le d_C\le1$, $d_O=0$, and the order constraints among the listed closures and $O,V$. These values extend by assigning the maximum of the listed values below each set. At an optimizer with $c_*>0$, $d_V=1$ by scaling. Formula~\eqref{eq:levels} gives $Y(0)\le-nc_*+B$ for a fixed $B$ and origin probability at least $|L|^{-1}e^{-n}$. Take $n=\lceil(t+B)/c_*\rceil$ with $B\ge0$.
\end{proof}

If the max inequality itself fails, Lemma~\ref{lem:types} gives uniform tables with all tests negative on every row by a margin growing linearly in $n$. No positive moment parameter works. In general the optimization over valid combinations still involves the entropy cone.

\lead{An exact chain.}
Without dependencies take $F_j=I(X_1\cdots X_j;X_{j+1})$, $1\le j\le q$. Their sum telescopes to $\sum_i H(X_i)-H(X_1\cdots X_{q+1})$, of cost one. Thus $P\{Y\le-t\}\le e^{-qt}$. This is the supremum for every $t>0$. Start $X_1$ uniformly on $m$ symbols. At each step independently resample uniformly with probability $\delta=e^{-t}$ and otherwise copy the last symbol. Every marginal is uniform. On a change of symbol the log likelihood ratio of conditional to marginal probability is $\log\delta=-t$. The chance of a change at every step is $(\delta(1-1/m))^q$. Let $m$ tend to infinity. The case $q=1$ with a constant conditioning variable also gives the conditional mutual information entry in Table~\ref{tab:cost}.

\section{Sharp powers for products of fiber sizes}\label{sec:fibers}

In a table $R$ of $m$ distinct rows write $f_A(x)=|\{y\in R:y_A=x_A\}|$ and $S=\sum_A a_A$, including coefficients on constant and full projections. Assume $O\ne V$, since otherwise every nonempty table has size one. Define
\[
              c^+(F)=\max_{\substack{U\text{ upward closed}\\
                         O\notin U,\ V\in U}}-\sum_{\cl A\in U}a_A .
\]
Here $+$ indicates a required selection. The value can be negative. One can force $V$ in Section~\ref{sec:cut} by removing it and adding its weight to the answer.

\begin{theorem}[Full fibers]\label{th:fiber}
For arbitrary real coefficients the least exponent $\theta$ giving
\begin{equation}\label{eq:fiber}
                   \sum_{x\in R}\prod_A f_A(x)^{a_A}\le m^\theta
\end{equation}
on every permitted nonempty table is
\begin{equation}\label{eq:power}
          \theta=S+\max\left\{
            1-\min_{h\in\K,\,h_V=1} F(h),\ c^+(F)\right\}.
\end{equation}
No finite multiplicative constant permits a smaller exponent.
\end{theorem}

\begin{proof}
Test $\theta=S+u$. Under the uniform law we have $\log f_A(x)=\log m-s_A^P(x)$ and $s_V^P=\log m$. Thus \eqref{eq:fiber} says precisely $\E_P e^{-G(s^P)}\le1$ for
\[
                          G(v)=F(v)+(u-1)v_V .
\]
By Theorem~\ref{th:moment} we need validity of $G$ and cost at most one. Validity says $u\ge1-\min_{h\in\K,\,h_V=1}F(h)$, since only the zero profile has $h_V=0$. The section is compact by monotonicity and nonempty by sharing a random bit on all columns outside $O$. Every nonempty upward family contains $V$, giving $c(G)=\max\{0,c^+(F)+1-u\}$. The required cost condition is $u\ge c^+(F)$. Unboundedness of the moment on failure proves the last assertion.
\end{proof}

The two terms correspond to different ways to get a large sum. On a quasi-uniform table every fiber at $A$ has size $m/|\pi_A R|$. Lemma~\ref{lem:types} applied to a minimizing $h$ approaches the first exponent. The single row of Section~\ref{sec:rare} approaches the second because the selected fibers have size one and all others have size of order $m$.

\lead{Nonnegative powers without dependencies.}
Discard the full set since $f_V=1$ and update $S$. Then $c^+(F)=0$ by selecting just $V$. To minimize $F$ order the columns, and let $u_i$ denote the conditional entropy of the $i$th given its predecessors. By the chain rule $H(A)\ge\sum_{i\in A}u_i$. Weighting and adding shows that the minimum on unit joint entropy is the smallest total weight covering any column. A single random column attains this, so
\[
                \theta=S+\max\left\{0,1-\min_{i\in V}\sum_{A\ni i}a_A\right\}.
\]
For two columns with powers two on each singleton, regular tables give at most $m^3$ but the true exponent is four. Take the union of one row and one column of a $k\times k$ grid. It has $m=2k-1$ points and the intersection point alone contributes $k^4$. In the other direction, when all powers are nonpositive and dependencies are allowed, factor out $m^{a_A}$ for $\cl A=O$. Sharing one random bit off $O$ minimizes the residual form at unit joint entropy. The first term then wins, giving exponent one on the remaining sum.

\lead{Where deciding validity enters.}
Given rational coefficients take any rational $\lambda>0$ with $\lambda\sum_A|a_A|\le1$. Validity of $F$ is equivalent to
\[
              \frac1m\sum_{x\in R}\prod_A
                  (f_A(x)/m)^{\lambda a_A}\le1
\]
on every table. This follows from Theorem~\ref{th:moment} since $\lambda c(F)\le1$ automatically. Even without dependencies one can first replace each entropy $H(A)$ by $H(AZ)-H(Z)$ with a fresh common column $Z$. Conditioning and then taking $Z$ constant show equivalence. The coefficients now sum to zero and all sets used contain $Z$. Thus any hardness for exact validity transfers to this restricted comparison. The reduction does not settle computability of approximations to \eqref{eq:power}. Indeed with $\lambda\sum_A|a_A|<1/2$ the first term necessarily wins for $\lambda F$, so numerical approximation of the exponent and of the normalized entropy minimum reduce to one another by rescaling and the finite cut.

\section{Projected completions and global degree counts}\label{sec:degrees}

A full fiber counts rows. Often a continuation should be counted only once, however many full rows produce it. Let
\[
 d_{A,B}(a)=|\{y_B:y\in R,\ y_A=a\}|,\qquad a\in\pi_A R.
\]
Write $d_{A,B}(x_A)$ for the count at a row $x$. The sets $A,B$ may overlap. We call $a$ a key, without requiring that it determine a full row. The global degree statistic of order $p$ is
\[
 D_{A,B,p}=\left(\sum_{a\in\pi_A R}d_{A,B}(a)^p\right)^{1/p}
 \quad(0<p<\infty),\qquad
 D_{A,B,\infty}=\max_{a\in\pi_A R}d_{A,B}(a).
\]
Keys here are counted once each. For $p<1$ this is a quasi-norm. Taking $A=\varnothing$ counts the projection onto $B$ at every order.

Fix finite lists of local queries $i=(A_i,B_i)$ and global queries $j=(A_j,B_j,p_j)$. We abbreviate their statistics by $d_i(x_{A_i})$ and $D_j$. Consider sequences of tables $R$ with $\log|R|=O(n)$ and nonempty $E\subseteq R$. The data to be realized are the limits
\begin{equation}\label{eq:query}
 n^{-1}\log|E|\to e,\quad
 n^{-1}\log d_i(x_{A_i})\to z_i\ \text{uniformly for }x\in E,\quad
 n^{-1}\log D_j\to b_j.
\end{equation}
One may prescribe $\log|R|/n$ by including a global query $(\varnothing,V,\infty)$. A local query $(A,V)$ then prescribes the loss on $A$ through $\log |R|-\log d_{A,V}(x_A)$. In particular global alphabet bounds and local losses in uniform tables now fit in one problem.

\subsection{Which rows are needed?}

Use a finite collection of random rows $Y^s$ defined on a single probability space. Each has a specified closed contact set $C_s$.
\begin{itemize}
\item The root $Y^0=X$ has $C_0=V$.
\item For each local query take one further row with $C_s=\cl{A_i}$.
\item For each global query take one further row with $C_s=O$.
\end{itemize}
Each row obeys all the dependencies individually. Require literal equality $Y^s_{C_s}=X_{C_s}$ almost surely. No other agreements or conditional independence requirements are imposed. In particular these are auxiliary rows, with no requirement that their distributions match the root's.

Take the closure of the positive multiples of entropy profiles of these \emph{joint} laws, using all the variables indexed by row and column. Write $H$ for such a profile, with $H(B\mid A)$ denoting the difference $H(A\cup B)-H(A)$, also at a limit. For short, set
\[
           u_s(A,B)=H(Y^s_B\mid Y^s_A),\qquad
           v_s(A)=H(Y^s_A).
\]

\begin{theorem}[Degree profiles]\label{th:degrees}
A finite vector in \eqref{eq:query} is realizable exactly when some such $H$ satisfies
\begin{equation}\label{eq:copies}
 \begin{aligned}
  e &= H(X),\\
  z_i &= \max_{s:\,A_i\subseteq C_s}u_s(A_i,B_i),\\
  b_j &= \max_s\{u_s(A_j,B_j)+v_s(A_j)/p_j\}.
 \end{aligned}
\end{equation}
Here $1/\infty=0$. If a global statistic has only a limsup upper bound, omit its designated row and bound its maximum from above by the budget.
\end{theorem}

The number of variables in the test depends on the schema and query lists alone. The contact sets distinguish the rows supplying a continuation at the root from rows that only affect global counts. A list of separately feasible marginal entropy profiles would leave their compatibility unresolved.

\subsection{Extraction from a table}\label{sec:extract}

Start with any distribution of $X$ on $R$. For query $i$ choose a uniformly random distinct $B_i$ value available above $X_{A_i}$. Complete this pair to any compatible row, which agrees with $X$ on $\cl{A_i}$. This row has
\[
         u_s(A_i,B_i)=\E\log d_i(X_{A_i}).
\]
Every random row on the table sharing $X_{A_i}$ has conditional entropy at most this expectation by the support size bound. This applies to all rows in the local maximum.

For any row $Y$ on $R$ with $A$-marginal $q$ the degree inequality \citep[cf.][]{degree} extends directly to all $p>0$,
\begin{equation}\label{eq:degree}
 H(Y_B\mid Y_A)+\frac{H(q)}p
    \ \le\ \sum_a q_a\log d_{A,B}(a)+\frac{H(q)}p
    \ \le\ \log D_{A,B,p}.
\end{equation}
For finite $p$ the last slack is $1/p$ times the divergence of $q$ from weights proportional to $d_{A,B}(a)^p$. Choose these weights and again use uniform projected continuations to attain both bounds. For $p=\infty$ concentrate on one largest fiber and sample its distinct values uniformly. All these rows agree with the root on $O$. Sample the auxiliaries conditionally independently given $X$ to obtain one joint law.

Now take $X$ uniform on $E$. The first two statistics in \eqref{eq:copies} before normalization equal $\log|E|$ and the corresponding means of log counts, and every global maximum equals $\log D_j$. Each row has entropy at most $\log|R|$, so by subadditivity the entire scaled vector is bounded. Take a convergent subsequence. Finiteness of the lists allows passage of the maxima to the limit. Upper budgets use only the bounds in \eqref{eq:degree}.

\subsection{Realization by one union}\label{sec:union}

Apply Lemma~\ref{lem:types} to the entire joint profile. Project onto each row $Y^s$ to obtain a table $R_s$ of column words. Leave words on $C_s$ unchanged and tag every other word with $s$ in an alphabet disjoint from the untagged words and the other tags. Form $R$ by set union of the resulting tables. Use the root table as $E$. Duplicate rows in the union are counted once.

Each table obeys the dependencies. If rows from distinct tables agree on $A$, then $A$ lies in both contact sets, hence so does $\cl A$. Each of the two rows comes from a joint word, with a root word agreeing on its contact set. These root words agree on $A$ and therefore on $\cl A$. So the two rows agree on $\cl A$ as well. This proves all cross-table dependencies.

At a root word $x$, precisely the tables with $A\subseteq C_s$ supply values above $x_A$. Every such table covers every root key by the joint projection. The degree within it is constant on the key support, equal to
\begin{equation}\label{eq:ratio}
                    \frac{|\pi_{A\cup B}R_s|}{|\pi_A R_s|}.
\end{equation}
Indeed every projected word in either projection has the same number of preimages in the joint type class. Tagging preserves sizes. The degree of the union is between the largest contributing degree and their sum. Thus the limiting log count is the specified local maximum, uniformly.

For a global query extend each degree vector by zeros to the common key support, writing $d_s(a)$ for its entries and $k$ for the number of tables. The union degree lies between $\max_s d_s(a)$ and $k\max_s d_s(a)$. Consequently, at every finite $p>0$,
\[
 \max_s D_{s,p}\ \le\ D_{A,B,p}\ \le\
     k\left(\sum_s D_{s,p}^p\right)^{1/p}\le k^{1+1/p}\max_s D_{s,p},
\]
where $D_{s,p}$ is the statistic of $R_s$. At infinity the factor is $k$. This argument also covers $p<1$. Each $D_{s,p}$ equals \eqref{eq:ratio} times $|\pi_A R_s|^{1/p}$, giving exactly the required rate. The sizes of $R_s$ grow at most exponentially by the finite joint profile. This proves Theorem~\ref{th:degrees}. \hfill$\square$

\subsection{Signed inequalities with constant one}

\begin{corollary}\label{cor:signed}
For real coefficients $a_i,w_j$, the inequality
\begin{equation}\label{eq:signed}
               \sum_{x\in R}\prod_i d_i(x_{A_i})^{a_i}
                       \le \prod_j D_j^{w_j}
\end{equation}
holds on every permitted nonempty table exactly when
\begin{equation}\label{eq:linear}
                       e+\sum_i a_i z_i\le\sum_j w_j b_j
\end{equation}
for all profiles in \eqref{eq:copies}. In this test one may keep only the root, the local rows for $a_i>0$ and the global rows for $w_j<0$, taking all maxima over the retained rows.
\end{corollary}
\begin{proof}
If \eqref{eq:linear} fails, construct the union of the given rows' tables as in Section~\ref{sec:union}. Restrict the sum to the root rows. Uniform log convergence on that table works for both signs and gives an exponentially growing violation. The construction uses only rows present, so this argument works for either list.

Conversely take the root distribution proportional to the summand on the left of \eqref{eq:signed}. The log of the entire sum is exactly $H(X)+\sum_i a_i\E\log d_i(X_{A_i})$. Extract the rows as in Section~\ref{sec:extract}. With the full list this gives \eqref{eq:signed} by \eqref{eq:linear}. If an auxiliary row is omitted, a local maximum with negative coefficient can only decrease, raising the left side in \eqref{eq:linear}, and a global maximum with positive coefficient can only decrease, lowering its right side. The maxima whose designated rows remain are unchanged.
\end{proof}

In the two-column grid example the root alone always satisfies
\[
                  H(XY)+2H(Y\mid X)+2H(X\mid Y)\le3H(XY).
\]
The intersection point can instead be a constant root with one auxiliary row varying on each axis. If each varied coordinate has entropy one, both local exponents equal one while the table-size exponent is one. This yields four on the left against three on the right. It explains why separate suppliers matter even with a single global bound.

\subsection{The entire range of orders}

The finite test also describes limits as functions of the order, including both extremes. For $0<\tau<1$ put $p=\tau/(1-\tau)$ and set
\[
 G_{A,B}(\tau)=\tau\log D_{A,B,p},\qquad
 G_{A,B}(0)=\log|\pi_A R|,\qquad
 G_{A,B}(1)=\log D_{A,B,\infty}.
\]
By \eqref{eq:degree} and its equality cases this is the maximum over laws of a row $Y$ on $R$ of
\[
                 \tau H(Y_B\mid Y_A)+(1-\tau)H(Y_A).
\]
It is convex and $\log|R|$-Lipschitz. For a union of $k$ tables, $G$ exceeds the largest individual $G$ by at most $\log k$ uniformly in $\tau$, since $\tau(1+1/p)=1$ and the endpoint bounds follow by counting.

\begin{corollary}\label{cor:curves}
Fix local limits, a finite log size rate and continuous target functions on $[0,1]$ for finitely many pairs $(A,B)$. Uniform convergence of $G_{A,B}/n$ to those targets on the same tables is possible exactly when every finite restriction to rational $\tau\in[0,1]$ passes Theorem~\ref{th:degrees}, including the fixed data each time.
\end{corollary}
\begin{proof}
At zero use the projection count, at one the maximum, and elsewhere divide the target by $\tau$ to obtain the log degree statistic. Necessity follows by restriction. For sufficiency choose successive dyadic meshes of width $2^{-l}$. For each $l$ there is a sequence of tables within $1/l$ of all the specified limits on that mesh, including the fixed data, for every sufficiently large $n$. Switch sequences at strictly increasing cutoffs. The scaled Lipschitz constants are bounded by the size rates. Uniform continuity of each target and approximation on each mesh give uniform convergence.
\end{proof}
This uses increasingly many auxiliary rows in the tests. It makes no finite-dimensional assertion for the entire family of orders.

\section{Individual rows near an entropy optimum}\label{sec:rigid}

We give two applications to tables with projection bounds. The first works for arbitrary affine consequences of a bounded polytope of entropy constraints. The second gives an exact finite tail in an example where a general exponential bound misses a useful prefactor.

\subsection{Rigidity and deviations}

Suppose $Y=b+F(s^P)$ and $b+F(H_Q)\ge0$ for every reweighting of the support. Choose $c>0$ with $c\ge c(F)$. By Section~\ref{sec:transfer} we have $\E e^{-Y/c}\le1$. If $\E Y=0$, strict convexity gives $Y=0$ at every support point. More quantitatively, writing $Y_-=\max(0,-Y)$,
\[
               \E[(Y_-)^2]\le2c\E Y,\qquad
               \E |Y|\le \E Y+2\sqrt{2c\E Y}.
\]
Use $e^u\ge1+u+(\max(0,u))^2/2$ and Cauchy--Schwarz. The square root is necessary in general. For the binary pair law $P(x,y)=(1+\eps(-1)^{x+y})/4$, the observed mutual information is $\log(1\pm\eps)$ with probabilities $(1\pm\eps)/2$. The mean is asymptotic to $\eps^2/2$ and its mean absolute value to $\eps$ as $\eps\downarrow0$.

Suppose now that a bounded polytope contains the entropy profile of every distribution on a table $R$. Let $B$ maximize $h_V$ on the polytope and let $J$ be affine, vanishing throughout the optimal face. Define
\[
          M=\max_{v\text{ a vertex},\ v_V<B}\frac{|J(v)|}{B-v_V}
\]
with empty maximum zero. By convexity $M(B-h_V)\mp J(h)\ge0$ everywhere in the polytope. For the uniform law put $\delta=B-\log|R|$. Since $s_V=\log|R|$ is constant, we obtain for either sign
\[
               P\{\pm J(s^P)\ge M\delta+t\}\le e^{-t/c_\pm}
                 \qquad(t>0),
\]
where $c_\pm$ is the cost of the linear part of $M(B-h_V)\mp J(h)$. A zero cost gives no exceptions, by concentrating $Q$ in the change-of-law argument.

At $\delta=0$ the mean-zero conclusion forces $J(s^P)=0$ everywhere. In particular, if $H(B'\mid A)=u$ is forced on the optimal face, each supported key has exactly $e^u$ distinct $B'$ continuations, equally likely, by the constant conditional loss. A nonintegral $e^u$ rules out attainment. Nothing here requires the same set of continuations at different keys.

\subsection{A sharp small-fiber bound}\label{sec:boxes}

Consider a key column and $d\ge2$ satellite columns. Write $f_a$ for the number of full rows at key $a$ and $m$ for the table size. Suppose every projection omitting one column has size at most $N^d$. If $X$ is a uniformly sampled row and $A$ its key, then for $0<q<N$,
\begin{equation}\label{eq:box}
                  P\{f_A\le q^d\}\le
                         \frac{N^{d+1}/m-1}{N/q-1}.
\end{equation}

Indeed let $b_{ai}$ count projections within key $a$ omitting satellite $i$. The chain rule on a uniform fiber gives $f_a^{d-1}\le\prod_{i=1}^d b_{ai}$, since each column's conditional contribution is counted at least $d-1$ times. By H\"older,
\[
        \sum_a f_a^{1-1/d}\le\prod_{i=1}^d(\sum_a b_{ai})^{1/d}\le N^d .
\]
Thus $\E f_A^{-1/d}\le N^d/m$. The projection omitting the key gives $f_A\le N^d$. Subtract the floor $1/N$ before applying Markov's inequality to get \eqref{eq:box}.

For integers $q\mid N$ with $q<N$, take $1\le h<N$ keys carrying the full box $[N]^d$ and $(N-h)(N/q)^{d-1}$ other keys carrying the same subbox $[q]^d$. Every projection bound is tight. The small keys contain $(N-h)N^{d-1}q$ rows altogether, and $m=hN^d+(N-h)N^{d-1}q$, giving equality. This controls the distribution seen from a sampled row. Results on symmetric difference from boxes address a different stability question \citep{ellis}.

\section{What the results use}\label{sec:scope}

\lead{Information on one observation.}
Pointwise information content and its order structure are well established. For instance \citet{finn} study a lattice for decomposing the information in an outcome. The elementary reciprocal-likelihood argument in the introduction already handles the ordinary mutual information tail. Theorem~\ref{th:moment} asks for one exponential test that works for any given linear entropy inequality, including non-Shannon ones.

For two different laws, \citet{ibinson} characterize the marginal relative entropy cone by monotonicity. Their upward families and realization via secret sharing are especially close to the geometry here. Variational passages between entropy and functional inequalities also have a substantial history, including Brascamp--Lieb duality \citep{liu}. We use the elementary finite Gibbs identity. In the present problem the marginal probabilities, the sampling weights and the rare observations come from \emph{one} law. The second law in the upper bound is determined by tilting or conditioning. For necessity we must construct a law admitting the desired joint losses on an event of the right probability while retaining all dependencies. The uniform constructions in Sections~\ref{sec:rare} and~\ref{sec:joint} accomplish this.

Conditioning on one event simultaneously for many projections also appears in the graph profile work of \citet{lund}. Their common-event argument obtains entropy bounds from second moments. Here the prescribed quantity is the loss under the original law, uniformly throughout the event. Equations~\eqref{eq:joint} and~\eqref{eq:dual} retain its probability cost. Theorem~\ref{th:multi} further optimizes that cost for max inequalities. The separation principle giving existence of a valid mixture is due to prior work \citep{decision}.

\lead{Counting with entropy.}
The links from entropy inequalities to cardinalities and other notions of information are extensive \citep{chan,shen}. For conjunctive queries, \citet{gogacz} characterize worst-case bounds under dependencies, and \citet{closed} use the closure lattice. For norm orders, the bound in \eqref{eq:degree} already appears in \citet[Eq.~(7)]{degree}. Their Theorem~1.1 and Appendix~D.2 treat join-size upper bounds and asymptotic tightness. Related recent work \citep{output} recouples distributions across separators to exploit output projections. Our question concerns simultaneous local and global counts in a single relation. A designated set of root rows, auxiliary rows sharing particular keys, and one tagged union let us prescribe lower as well as upper rates, including signed comparisons. We do not give a query evaluation algorithm.

Only the cost calculation, given validity, is claimed to be efficient. For context, Chen's recent preprint \citep[Thm.~2]{chen} reports co-r.e.-completeness of exact validity of linear information inequalities, even at some fixed arity. Conditional on that result, the restricted rational comparison in Section~\ref{sec:fibers} is also co-r.e.-complete. The reduction there gives hardness. To enumerate counterexamples, enumerate finite tables and use increasing precision for real powers of positive integers until a strict violation is certified, dovetailing the searches. No other result here uses that undecidability claim.

\lead{Verification and limits.}
The accompanying \href{https://github.com/joshnunley/entropy-deviations/tree/v2.0.0}{verification source}, version 2.0.0, proves every theorem, corollary, lemma and worked example of this paper in Lean. The proofs use only Lean's three standard axioms and assume no result of another paper. They include the type approximation of Lemma~\ref{lem:types}, the separation and limiting arguments, the exact chain and all entries of Table~\ref{tab:cost}, the coupling of the auxiliary laws, the tagged union at every order and the passage to whole curves. The Zhang--Yeung inequality is proved there as well, by drawing two rows independently given a common key. The guide names the Lean theorem behind each result and gives a replay command. Rational calculations independently check small lattices and examples, and no theorem depends on them. Three things are not formalized: the running time of the cost calculation, the complexity statements that rest on Chen's preprint, and the comparisons with the literature.

\lead{AI assistance.}
Under the author's direction, OpenAI Codex (GPT-6) developed mathematical arguments and examples, searched for related work, drafted and revised the text, and prepared the code, the computational checks and the Lean proofs of the first version. Claude (Anthropic) formalized the complete statements in Lean (32 of 53 modules), working from the written proofs by Codex, which also wrote the remaining modules.

\end{document}